\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Optimal Shellsort gap sequences for 48 to 74 keys},
  pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[1]
\newcommand{\code}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\E}{\mathcal E}
\newcommand{\G}{\mathcal G}
\newcommand{\D}{\mathcal D}
\newcommand{\wt}{\omega}

\title{Optimal Shellsort gap sequences for 48 to 74 keys}
\author{}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For each length from 48 to 74 we determine the minimum worst-case
number of key comparisons in Shellsort and list all minimizing
reduced gap sequences. There are 53 minimizers, counting each length
separately. Four tie at 631 comparisons for 64 keys. A certificate of
input permutations excludes every unlisted reduced sequence.
For the matching upper bounds we order interchangeable chains, then
maximize a path score in descending rank order. A dynamic program
on chain counts bounds the cost of the missing ranks. Local integer
potentials recover part of the information lost by counting.
For 48 keys a separate Lean proof checks both universal bounds, giving
the minimum 418 and exactly two minimizers.
\end{abstract}

\section{Introduction}\label{sec:intro}

A single expensive input can give the right worst-case count for a
Shellsort gap sequence. It cannot tell us whether a still more expensive
input exists, or whether another sequence would do better. At 64 keys,
for example, Dokken~\cite[Section~6]{Dokken} found inputs costing 631
comparisons for each of four promising sequences. We prove that 631
suffices for all four and that each of the other $2^{62}-4$ sequences
needs at least 632 comparisons on some input.

\subsection{Model and result}

Shellsort~\cite{Shell} uses a fixed list $H$ of strictly decreasing
positive gaps ending at 1. At gap $h$ it sorts the chains of positions
$r,r+h,r+2h,\ldots<n$, for $0\le r<h$, by straight insertion.
The input has distinct keys, which we represent by ranks $0,\ldots,n-1$.
To insert a key we scan its sorted predecessors backwards, shifting
larger keys until a smaller one stops the scan or we run out of
predecessors. Count each key comparison, including the stopping one.
There is no sentinel. Index tests are free.

A \emph{reduced table} has all gaps below $n$. Larger gaps do nothing,
so their deletion preserves every comparison count. Write $\G_n$ for
the $2^{n-2}$ reduced tables at size $n\ge2$. For an input $x$ let
$\mathcal C(H,x)$ be the count just defined. We study
\[
  W_n(H)=\max_{x\in S_n} \mathcal C(H,x),
    \qquad T(n)=\min_{H\in\G_n} W_n(H).
\]
The order of optimization fixes one table for all inputs of a given size.

\begin{theorem}\label{th:main}
For each $48\le n\le74$, Table~\ref{tab:results} gives $T(n)$ and
all the reduced tables $H$ with $W_n(H)=T(n)$.
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact optima, with gaps in execution order.
The four suffixes are
$A=(26,9,7,4,1)$, $B=(21,11,9,4,1)$,
$C=(32,11,9,4,1)$ and $D=(30,11,9,4,1)$.
Thus $57B$ prepends 57 to $B$, and $(65,60,B)$ prepends 65 and 60.
The last two columns count permutations read in the lower check
(with multiplicity) and reverse states expanded across all minimizers.}\label{tab:results}
\smallskip
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrlrr@{}}
\toprule
$n$ & $T(n)$ & All minimizing reduced tables & Examples & Masks \\
\midrule
48 & 418 & $A, 47A$ & 710,015 & 1,375,208 \\
49 & 432 & $48A, B, 45B$ & 1,014,771 & 3,703,861 \\
50 & 445 & $A, 49B$ & 1,733,157 & 2,426,146 \\
51 & 458 & $B, 50B$ & 2,096,197 & 6,709,871 \\
52 & 470 & $B, 51B$ & 2,365,452 & 15,705,131 \\
\addlinespace[2pt]
53 & 482 & $B$ & 2,708,699 & 9,407,133 \\
54 & 493 & $B, 53B$ & 2,747,347 & 742,881 \\
55 & 505 & $53B$ & 2,261,001 & 78,714,552 \\
56 & 519 & $B$ & 3,931,419 & 19,724,147 \\
57 & 534 & $56B$ & 5,282,803 & 26,157,148 \\
\addlinespace[2pt]
58 & 548 & $56B, C$ & 4,624,414 & 71,730,569 \\
59 & 562 & $57C, 58C$ & 3,941,504 & 34,717,727 \\
60 & 575 & $C, 59C$ & 4,032,402 & 20,324,097 \\
61 & 588 & $60C$ & 3,350,912 & 17,116,292 \\
62 & 601 & $61D$ & 2,994,730 & 20,144,200 \\
\addlinespace[2pt]
63 & 617 & $D, 62D$ & 5,443,117 & 19,804,540 \\
64 & 631 & $57B, 59B, 60B, 62B$ & 8,755,505 & 460,297,737 \\
65 & 644 & $59B$ & 4,895,592 & 323,269,412 \\
66 & 659 & $B, 60B, 61B, (65,60,B), C, D, 65D$ & 8,981,205 & 749,511,494 \\
67 & 674 & $66B, C, D, 65D, 66D$ & 10,729,310 & 155,243,497 \\
\addlinespace[2pt]
68 & 689 & $67C$ & 14,724,345 & 7,241,078 \\
69 & 705 & $56B$ & 23,130,861 & 1,535,591,922 \\
70 & 719 & $68C$ & 29,661,159 & 3,529,347 \\
71 & 734 & $C, (69,67,C), (70,67,C)$ & 24,142,722 & 40,997,905 \\
72 & 748 & $71D$ & 22,039,777 & 2,167,940 \\
73 & 761 & $D$ & 21,761,009 & 5,879,726 \\
74 & 775 & $73D$ & 24,382,207 & 137,653,695 \\
\bottomrule

\end{tabular*}
\end{table}

\subsection{Previous work and scope}

\noindent
{\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllp{.53\linewidth}@{}}
\toprule
Source & Date & Keys & Worst-case comparisons \\
\midrule
Lee~\cite{Lee} & 2021 & $\le 16$ & Exact minima \\
Dokken~\cite{Dokken,DokkenCode} & 2026 & $\le47$ & All optima, ending at 405 for $46A$ alone \\
Kazeshima~\cite{Kazeshima} & 2026 & 17--23 & Independent computational confirmation \\
Dokken~\cite[\S6]{Dokken} & 2026 & 64 & $W_{64}(H)\ge631$ for $H=57B,59B,60B,62B$ \\
This paper & 2026 & 48--74 & Exact minima and all ties, including $T(64)=631$ \\
\bottomrule
\end{tabular*}}\par\smallskip
\noindent
Dokken~\cite[Sections~2, 5]{Dokken} counts comparisons as here, lists
gaps in reverse order and confirms Lee's minima. We found no earlier
exact values for 48--74 as of 18 December 2026.

The asymptotic gap between Pratt's $O(n\log^2 n)$ upper bound~\cite{Pratt}
and the $\Omega(n(\log n/\log\log n)^2)$ lower bound of Plaxton, Poonen
and Suel~\cite{PPS} remains open.

\subsection{Proof outline}

Put $t$ equal to the proposed value in a row of Table~\ref{tab:results}.
Section~\ref{sec:lower} covers every table with an example reaching
$t+1$, except for the listed tables, for which we have examples reaching
$t$. This leaves 53 upper bounds to prove.

Sections~\ref{sec:paths} and~\ref{sec:bound} give a common algorithm
for the upper bounds. We use Dokken's ideas of charging costs in rank
order, isolating the initial passes and using a single input to exclude
many extensions~\cite[Sections~3--4]{Dokken}. Two reductions are
particularly useful here. An exchange argument orders entire chains
without decreasing the worst cost. A second, cheaper dynamic program
on counts bounds the part of a rank path still to be constructed.
We strengthen this bound by accounting for pairs of chain shapes.
Section~\ref{sec:formal} gives a separate proof for size 48, including
the computational steps, in Lean. Section~\ref{sec:replay} describes
how to check the calculations.

One feature of the result illustrates why we need coverage beyond
nearby tables. At size 71, $C$ and $(70,67,C)$ are optimal. Each of
$70C$ and $67C$ admits an input costing 735. Likewise $(69,67,C)$ is
optimal and $69C$ admits an input costing 735. Thus two initial passes
together restore optimality when either pass by itself loses it.

\section{Excluding tables with input permutations}\label{sec:lower}

If an inserted key has $j$ predecessors in its chain, of which $a$
are smaller, its comparison count is
\begin{equation}\label{eq:insert}
  j-a+[a>0] = j-(a-1)_+, \qquad u_+=\max(0,u).
\end{equation}
Here $[\,\cdot\,]$ denotes the indicator. There are $j-a$ shifts
and a stopping comparison exactly when $a>0$. Each pass at gap $h<n$
therefore costs at least $n-h$, with equality on an already ordered
input.

\begin{lemma}[Extension by larger gaps]\label{lem:span}
Let $s(x)$ be the largest distance $j-i$ of an inversion $x_i>x_j$
with $i<j$, or zero if none exists. Suppose $\mathcal C(P,x)=b$ and
$s(x)<q<n$, with $q$ larger than all gaps of $P$. Prepending $q$ to $P$ gives cost $b+n-q$ on $x$.
Further prepending any larger gaps cannot reduce this cost.
\end{lemma}
\begin{proof}
Every pass of gap at least $q$ finds all its chains ordered on $x$,
so it leaves $x$ unchanged and pays the minimum for that pass.
\end{proof}

Fix the decisions on gaps through $p$. Write $P$ for the selected
gaps in execution order, including 1. The corresponding node represents
all tables obtained by prepending any subset of $p+1,\ldots,n-1$ to
$P$. It inherits a bound $b$ realized on $P$ by an input of span
$s(x)\le p$. At the roots use $p=9$ for $n=48$ and
$p=\max(10,n-64)$ otherwise. Take every subset of $2,\ldots,p$ and
use the sorted input, of cost $\sum_{h\in P}(n-h)$.

\head{Visiting a node.}
The certificate supplies a list $X$ of permutations at the node.
For $p\le s<n$ compute
\[
 b_s=\max\bigl(\{b\}\cup\{\mathcal C(P,x):x\in X,\ s(x)\le s\}\bigr)
\]
by direct simulation. Count $P$ once and report $(P,b_{n-1})$ as an
exception if $b_{n-1}<t+1$. For $q=p+1,\ldots,n-1$ in turn, form
$v=b_{q-1}+n-q$. If $v\ge t+1$, count $2^{n-1-q}$ tables as excluded.
Otherwise visit the child with cutoff $q$, suffix $(q,P)$ and inherited
bound $v$.

\begin{proposition}\label{prop:tree}
Every reduced table is counted exactly once. Each unreported table
has worst cost at least $t+1$, and every reported bound is attained
by an input for its table.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:span} applied to the input for $b_{q-1}$ proves both
the exclusion test and the child's invariant. Every proper extension
of $P$ has a unique smallest extra gap $q$. With this gap fixed, the
$n-1-q$ larger gaps are arbitrary. This partitions a node into $P$
and the stated branches. The roots partition all reduced tables.
\end{proof}

The checker counts $2^{n-2}$ tables at each size. Its only exceptions
are the entries of Table~\ref{tab:results}, all reported at exactly $t$.
The streams contain 142,680,752 visited nodes. For example, at size
71 the only exceptions are
\[
 (32,11,9,4,1),\quad (69,67,32,11,9,4,1),\quad
 (70,67,32,11,9,4,1),
\]
each at 734. Local optimization, reuse across tables and extensions of
shorter permutations helped find the inputs. The proof requires only
their replay.

\section{The maximum as a path problem}\label{sec:paths}

Write a surviving table as $(\D,g,h,\E)$. Here $\D$ is the possibly
empty list of leading gaps, $g,h$ start one of $A,B,C,D$, and $\E$
contains the last three gaps. Inspection of the table gives, for
every $d\in\D$,
\begin{equation}\label{eq:short}
 d>g,\qquad 2d\ge n,\qquad n-d\le g.
\end{equation}
The leading passes therefore have fixed costs $n-d$. We first
characterize the arrays $y$ just after the $g$ pass and how much can
be spent producing each one.

\subsection{The leading passes}

Say an array is \emph{ordered at $a$} if $x_i<x_{i+a}$ whenever both
indices exist. Equivalently, at each rank threshold the set of
positions at or below the threshold is closed under subtraction of
$a$ whenever the result is nonnegative.

\begin{lemma}\label{lem:preserve}
Sorting at gap $b$ preserves order at $a$.
\end{lemma}
\begin{proof}
Fix a threshold. Let $v_r$ count the positions at or below the
threshold in residue $r$ modulo $b$. Write $r+a=s+kb$ with
$0\le r,s<b$. All counted positions of residue $s$ except at most the
first $k$ chain positions require distinct counted positions of
residue $r$ by subtraction of $a$. Thus $v_s\le v_r+k$. Sorting at $b$
packs each residue into its initial $v_r$ positions. These inequalities
give the same closure for the packed set.
\end{proof}

The possible $y$ are exactly the arrays ordered at $g$ and each
$d\in\D$. Necessity follows from the lemma. For sufficiency take $y$
itself as input. If $2g\ge n$ the $g$ pass also has fixed cost $n-g$.
In what follows suppose $2g<n$, so every $g$-chain has at least two
positions. By~\eqref{eq:short}, every pair compared at a leading gap
joins the head of a source $g$-chain to the tail of a target $g$-chain.

We use a version of the front pair rule of \cite[Lemma~7]{Dokken}
that allows a chain to have both roles and a pair to lie in the
same chain. For a target chain $Q$ let $u_Q$ be the largest of the minima of
its required sources, or $-1$ if there are none. Let $j_Q$ be the
number of keys in $Q$ at most $u_Q$. Feasibility gives $j_Q<|Q|$.
\begin{lemma}\label{lem:initial}
For fixed feasible $y$ with $2g<n$ the largest possible cost at gap $g$
is
\[
 \sum_{i=0}^{n-1}\floor{i/g} - \sum_Q (j_Q-1)_+ .
\]
\end{lemma}
\begin{proof}
Just before this pass all leading orders hold. The last key of $Q$
must exceed $u_Q$, since every required head is at least its chain's
minimum. Its insertion loses at least $(j_Q-1)_+$ against the sum of
chain indices, by~\eqref{eq:insert}.

Put the minimum first in each chain, put the key of zero-based rank
$\max(1,j_Q)$ within $Q$ last, and fill the middle in decreasing order.
This meets every leading comparison, even for chains used both as
sources and as targets. The leading passes leave the array unchanged.
Each middle key has just one smaller predecessor. The final loss is
exactly $(j_Q-1)_+$.
\end{proof}

\subsection{An order on interchangeable chains}

\begin{lemma}[Exchange of chains]\label{lem:group}
Set aside the $g$-chains containing any endpoint of a leading
comparison. Group the others by their length and the residue of their
starting position modulo $h$. When maximizing the cost we may require
that, at each depth in a group, the keys decrease as the starting
position increases.
\end{lemma}
\begin{proof}
We use the insertion exchange of \cite[Lemma~5]{Dokken}. Within a
single insertion chain, exchanging an increasing pair $x<y$ cannot
lower the comparison count. By~\eqref{eq:insert} this count is the
number of inversions plus the chain length minus the number of
left-to-right minima, including the first key. If $k$ intervening keys
lie strictly between $x$ and $y$, the inversion count increases by
$2k+1$. Only these $k$ intervening keys can become new minima in the
interior. The two endpoints gain at most one minimum in total, since a
minimum at the second endpoint after the swap requires a minimum at the
first before it. Later minima stay unchanged.

Take two neighboring chains in a group. Replace them by their
coordinatewise maximum on the left and minimum on the right, as
in Figure~\ref{fig:exchange}. Both remain strictly increasing down the
chains. Each swap is in a single $h$-chain, so the $h$ cost cannot fall,
and the array after that pass is identical. No leading constraint or
loss in Lemma~\ref{lem:initial} changes. Adjacent sorting sweeps on
the list of chains sort every depth simultaneously. This preserves
feasibility and proves the assertion.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.03cm,y=.57cm,every node/.style={font=\small}]
  \foreach \x in {0,4.8} {
    \node at (\x,3.15) {$4$};
    \node at (\x+1.3,3.15) {$15$};
    \draw[gray] (\x-.47,2.68) -- (\x+1.77,2.68);
    \draw[gray!55] (\x,1.7) -- (\x,1.31) (\x,.69) -- (\x,.30)
                   (\x+1.3,1.7) -- (\x+1.3,1.31) (\x+1.3,.69) -- (\x+1.3,.30);
    \node at (\x,2) {9};
    \node at (\x+1.3,2) {6};
    \node at (\x,0) {51};
    \node at (\x+1.3,0) {45};
  }
  \node[anchor=east] at (-.65,3.15) {Start};
  \foreach \d in {0,1,2} \node[anchor=east] at (-.65,2-\d) {Depth \d};
  \node at (0,1) {14}; \node at (1.3,1) {38};
  \node at (4.8,1) {38}; \node at (6.1,1) {14};
  \draw[<->] (.3,1) -- (1,1);
  \draw[->] (2.1,1) -- node[above] {exchange} (4,1);
\end{tikzpicture}
\caption{Two chains for $B$ at $n=66$. Their starts differ by $h=11$.
At depth one, positions 25 and 36 exchange keys. The columns remain
ordered at $g=21$, and each row now decreases.}\label{fig:exchange}
\end{figure}

\subsection{Revealing positions by rank}

Reveal the positions of $y$ in increasing order of key. A set $M$ of
revealed positions contains each position required to be smaller
than a member. The required inequalities are those for $g$, the
leading gaps and Lemma~\ref{lem:group}. Conversely, every path from
$\varnothing$ to the full set that adds one position at a time and
respects these implications gives such an array, by assigning ranks
in order of addition.

Consider an edge $M'\to M=M'\cup\{p\}$, with $p\notin M'$.
Set $r=p\bmod h$. For each residue $s$ modulo $h$, put
\[
 A_s=A_s(M)=\{i:s+ih\in M\},\qquad v_s=|A_s|,\qquad
 \Pi(v)=\{s+ih:0\le s<h,\ 0\le i<v_s\}.
\]
Thus $A_s$ specifies the shape in one chain, whereas $\Pi(v)$ is
the revealed set after sorting at $h$. Use the constant
\begin{equation}\label{eq:baseline}
 K=\sum_{d\in\D}(n-d)+
 \sum_{i=0}^{n-1}\bigl(\floor{i/g}+\floor{i/h}\bigr)+
 \sum_{d\in\E}(n-d).
\end{equation}
The edge weight will be
\begin{equation}\label{eq:edge}
  \wt(M,p)=c(v,r)-L(M,p)-J(M,p).
\end{equation}

\head{Loss at gap $h$.}
By~\eqref{eq:insert}, $L(M,p)=(|A_r\cap[0,\floor{p/h})|-1)_+$.
It counts the comparisons saved against the chain index of $p$.

\head{Loss at gap $g$.}
Take $J=0$ if $2g\ge n$. Otherwise for each target $Q$ with at least
one required source, charge its loss on the edge revealing the last
of its required heads. This event is visible in $M,p$ alone. Position
$p$ is one of those heads and all of them are in $M$. Charge the
number of nonhead positions of $Q$ in $M$. Exactly $j_Q$ members
of $Q$ are present, filled from the head, so this charge is
$(j_Q-1)_+$. Sum over the targets charged on the edge to get $J$.

\head{Excess at the remaining gaps.}
The newly revealed key is the largest revealed key. Just after gap
$h$, it is at $i=r+(v_r-1)h$ in the set $\Pi(v)$. Start $c(v,r)$ at zero.
For each $d\in\E$ in order, let $a$ count the revealed predecessors
of $i$ in its $d$-chain and $b$ the revealed keys in the whole chain.
Add
\begin{equation}\label{eq:tip}
 (\floor{i/d}-1)_+-(a-1)_+
\end{equation}
to $c$. Move the key to $(i\bmod d)+(b-1)d$. Pack the revealed set
to the beginning of each $d$-chain, preserving all the chain counts.

Indeed, \eqref{eq:tip} is the insertion cost minus $[i\ge d]$.
After sorting, the key is last among the revealed keys in its chain.
This tracks the position and set by induction~\cite[Lemma~1]{Dokken}.
The subtracted indicators sum to the last term of~\eqref{eq:baseline}.

\begin{proposition}\label{prop:path}
For every table in Table~\ref{tab:results}, $W_n(H)$ equals $K$
plus the maximum path weight from the empty to the full set.
\end{proposition}
\begin{proof}
Each path gives a feasible $y$. The best cost through gap $g$ is
attainable by Lemma~\ref{lem:initial}, or is fixed if $2g\ge n$.
The losses and excesses above account for every remaining term.
Conversely, Lemma~\ref{lem:group} permits a maximizing $y$ satisfying
all the path constraints, so some path gives the maximum.
\end{proof}

For example, the supplied input for $57B$ at size 64 gives $K=406$.
Its path after exchange has $\sum c=263$, $\sum L=37$ and $\sum J=1$,
so its cost is $406+263-37-1=631$.

\section{Bounding unfinished paths}\label{sec:bound}

To avoid visiting all sets, remove the largest remaining rank at each
step. We can discard a suffix if no compatible prefix scores enough.

\subsection{Projection to chain counts}

Call a vector $v$ admissible if $0\le v_r\le m_r$, where $m_r$ is
the length of residue $r$ modulo $h$, and $\Pi(v)$ is closed under
subtraction of $g$. For $56B$ at size 69 only, require closure also
under subtraction of the \emph{guard} $d=56$. Every actual path
projects to admissible vectors by Lemma~\ref{lem:preserve}. To reach
any such vector in the projection, add the members of $\Pi(v)$ in
increasing index order.

Dropping both losses from \eqref{eq:edge}, compute in order of
increasing $\sum_r v_r$
\begin{equation}\label{eq:forward}
 F(0)=0,\qquad F(v)=\max_r\{F(v-e_r)+c(v,r)\}\quad(v\ne0),
\end{equation}
where $e_r$ is the unit vector and $v-e_r$ must be admissible.
A prefix ending at $M$ has weight at most $F(v)$, since each of
its edges occurs in this calculation and both losses are nonnegative.

\subsection{Pair potentials}

Different shapes of an $h$-chain can give the same count and very
different losses. We recover some of the loss by keeping track of
the change in a sum of local potentials. This second bound is used
for $B,C,D$, where $h=11$ and $2g\not\equiv0\pmod h$.

In this subsection subscripts on residues are taken modulo $h$.
A pair of shapes in residues $r,r+g$ is compatible if each marked
position in the second residue has its predecessor at distance $g$
marked in the first, whenever that predecessor exists. With the guard,
also require the reverse implication at distance $d$, from the first
residue to the second. This is a condition on just these residues since
$d\equiv-g\pmod h$.

Fix a positive integer scale $\lambda$. Take any integer functions
$P_r(X,Y)$ on pairs of shapes, zero when both are empty or both full.
Write
\[
              P(M)=\sum_r P_r(A_r,A_{r+g}).
\]
For an edge into $v$ in residue $r$, put $a=r-g$, $b=r+g$.
Choose shapes $U,X,V$ of sizes $v_a,v_r,v_b$ in residues $a,r,b$,
respectively. Choose $z\in X$ and put $X'=X\setminus\{z\}$. Require
compatibility of $(U,X),(U,X'),(X,V),(X',V)$. Minimize
\begin{equation}\label{eq:local}
 \lambda (|X\cap[0,z)|-1)_+
   + P_a(U,X)-P_a(U,X') + P_r(X,V)-P_r(X',V)
\end{equation}
over these choices, and call the minimum $w_r(v_a,v_r,v_b)$.
There is a choice from the two packed sets on any admissible edge.
For fixed $X,z$ the minimizations over $U$ and $V$ are independent,
since $a,r,b$ are distinct.

Let $F_P$ be given by~\eqref{eq:forward} with edge weights
$\lambda c(v,r)-w_r(v_a,v_r,v_b)$ in place of $c(v,r)$.
\begin{lemma}\label{lem:potential}
Each prefix of weight $u$ ending at $M$ satisfies
$\lambda u\le F_P(v)+P(M)$.
\end{lemma}
\begin{proof}
On an actual edge $M'\to M$, take the three actual shapes and
$z=\floor{p/h}$ in \eqref{eq:local}. Only two terms of $P$ change,
so
\[
 w_r(v_a,v_r,v_b) \le \lambda L(M,p)+P(M)-P(M').
\]
Subtract from $\lambda c(v,r)$, use $J\ge0$, and sum along the
prefix. The potential differences telescope from $P(\varnothing)=0$.
The projected weight is at most $F_P(v)$.
\end{proof}

The potentials may be fitted by seeking large sums of local minima
along sampled projected paths. For example, the coefficients of the
minimizing expressions in~\eqref{eq:local} give a direction in which
to adjust the entries. We concentrated later samples on paths with
large scores after this adjustment and rounded the entries to integers.
The verifier takes the integers as given and recomputes every minimum.
No property of the fitting procedure enters Lemma~\ref{lem:potential}.

\subsection{The reverse calculation}

At each remaining mask $M$ retain the largest suffix score $s$ seen
there. Keep the pair only if
\begin{equation}\label{eq:cuts}
 \begin{aligned}
 K+s+F(v)&\ge t,\\
 \lambda(K+s)+F_P(v)+P(M)&\ge\lambda t .
 \end{aligned}
\end{equation}
For $A$ use only the first test. The threshold is $t$, one less than
the exclusion threshold of Section~\ref{sec:lower}.

\begin{center}
\begin{minipage}{.94\linewidth}
\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
Initialize the layer with the full mask at score zero.\\
\textbf{for} $k=n,n-1,\ldots,1$ \textbf{do}\\
\>Initialize an empty next layer.\\
\>\textbf{for each} $(M,s)$ in the layer and $p\in M$ \textbf{do}\\
\>\>Set $U=M\setminus\{p\}$. Skip if $U$ violates a path constraint.\\
\>\>Set $z=s+\wt(M,p)$. Skip if $(U,z)$ fails~\eqref{eq:cuts}.\\
\>\>Insert $(U,z)$ in the next layer, taking the maximum on duplicates.\\
\>Replace the layer by the next layer.\\
If the layer is empty report $W_n(H)<t$. Otherwise return $K+s(\varnothing)$.
\end{tabbing}
\end{minipage}
\end{center}

\begin{proposition}\label{prop:reverse}
The calculation returns $W_n(H)$ if $W_n(H)\ge t$ and reports
$W_n(H)<t$ otherwise.
\end{proposition}
\begin{proof}
Every retained score is the weight of an actual suffix. For any path
worth at least $t$ including $K$, all its suffixes pass~\eqref{eq:cuts}
by \eqref{eq:forward} and Lemma~\ref{lem:potential}. Replacing a suffix
by a higher scoring one at the same mask preserves every available
prefix. Inducting on the number of removals, each suffix of a maximizing
path of value at least $t$ is represented by a score at least as high.
At the empty mask this proves the equality by
Proposition~\ref{prop:path}. A complete path worth less than $t$ fails
the first test there because $F(0)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{prop:tree} and the reported exceptions give $W_n(H)>t$
for every unlisted $H$, and $W_n(H)\ge t$ for every listed $H$.
For all 53 listed tables the reverse calculation returns $t$.
Proposition~\ref{prop:reverse} gives the matching upper bounds. The
data and reproduction procedure are specified in
Section~\ref{sec:replay}.
\end{proof}

\head{Effect of the second test.}
For $B$ at size 54, the projection has 19,293,552 admissible vectors.
The first bound gives $K+F(v_{\rm full})=520$. Using it to cut
the reverse calculation at $t=493$ expands 21,347,044 masks. Adding
the second test reduces that count to 142,451. Both runs give the
exact maximum 493. These counts omit the forward calculations.

\section{A kernel proof for 48 keys}\label{sec:formal}

We give a second proof of the first row. The Lean theorem
\code{Shellsort.optimal48} asserts the validity of both tables and,
for every reduced $H$, the conjunction
\[
\begin{gathered}
 \exists x\in S_{48},\quad \mathcal C(H,x)\ge418,\\
 \bigl(\forall x\in S_{48},\ \mathcal C(H,x)\le418\bigr)
   \quad\Longleftrightarrow\quad H=A\ \text{or}\ H=47A .
\end{gathered}
\]
The definition of cost sorts each residue by insertion into a reversed
chain, interleaves the results, and sums the comparisons. The small
theorem \code{Shellsort.Demo.optimalThree} illustrates the same two
quantifiers by enumerating all six inputs and both tables. For 48 keys
we replace both enumerations by certificates.

\subsection{An interval proof of exclusion}

Code the optional gaps by 46 bits, with gap 2 most significant and
gap 47 least significant. The proof first shows that every reduced
table is represented. The two winners have consecutive codes
$10\,170\,484\,654\,080$ and $10\,170\,484\,654\,081$. Direct kernel
evaluation on two permutations gives cost 418. The remaining codes
are covered by 968,545 intervals, each with one input. We derived the
intervals from the lower stream, but check their coverage and costs
afresh.

Consider the first differing bit of the two inclusive endpoints of
an interval. The common more significant bits specify the same final
passes. Require every possible earlier pass, from the differing bit
through the least significant bit, to leave the input unchanged.
Require at most one of these bits to be set at the left endpoint.
If none is set, credit zero to this variable part. If one is set, say
at gap $q$, credit $48-q$. Every code in the interval then selects a
gap at most $q$ in this part, by comparison with the left endpoint.
For a singleton the entire table is fixed. Simulate the common passes
including gap 1, require total credit at least 419, and check the output
is the list of ranks. Preservation of the multiset proves input validity.

For example, the second interval of the certificate is $[2^{19},2^{21})$.
Its input has span 26 and costs 404 at gap 1. The optional gaps all
exceed 26, and at least one is 27 or 28. All leave that input unchanged.
The credit is therefore at least $404+(48-28)=424$.

Consecutive left endpoints specify half-open intervals, with a final
endpoint supplied for each block. Coverage follows by crossing from
an endpoint at most the desired code to one above it. In particular
the proof need not trust a sort order or an external count. The Lean
checker verifies 60 blocks, processing up to 16,384 intervals at once.

\subsection{A single upper certificate for both minimizers}

Gap 26 costs 22 comparisons and makes every pair $i,i+26$ increasing.
The optional gap 47 costs one comparison and guarantees that after
gap 26 the key at 0 is smaller than the key at 47. Call this last
condition $E$. It suffices to bound the cost from gap 26 onwards by
418 unconditionally and by 417 under $E$.

Reveal the positions just after gap 26 in increasing rank order.
For each residue $i$ modulo 9 let $x_i$ count revealed starts
$p<26$ with $p\equiv i\pmod9$, and $y_i$ revealed targets $p+26$
with $p<22$ and $p\equiv i\pmod9$. The projected state $s$ consists
of these nine pairs. We have
\[
 0\le y_i\le x_i\le 1+\floor{(25-i)/9},\qquad
 y_i\le 1+\floor{(21-i)/9},\qquad v_i=x_i+y_{i+1},
\]
with residue subscripts modulo 9. Encode each pair as
$x_i(x_i+1)/2+y_i$. The radices are $10,10,10,10,9,9,9,9,6$,
giving $393\,660\,000$ states. One step increments one $x_i$ or
one $y_i$. In reverse, the first option requires $x_i>y_i$ and
the second $y_i>0$.

Write $L$ for the actual gap-9 loss on this edge. Use the following
lower bound $\ell$, evaluated in the destination state.
\begin{itemize}
\item On adding a start in residue $i$ take
$\ell=[4\le i\le7\ \text{and}\ y_i=2]$.
In the indicated case the targets of the first two starts were
revealed earlier. Both starts therefore precede the new start and are
smaller.
\item On adding a target indexed by $i$, its position has residue
$r=i-1$ modulo 9. Take $\ell=(x_r-1)_+$. All revealed starts of
residue $r$ are predecessors.
\end{itemize}
For the later gaps $7,4,1$, let $f(v,r)$ be the \emph{full} charge
of this key in its actual residue $r$, computed as in
\eqref{eq:tip} with the subtracted indicators restored.

\head{The comparison at gap 47.}
Call a revealed set \emph{pending} when position 47 is still absent,
$y_3>0$ and $v_2\ge2$. Two facts allow us to save the extra comparison.
First, under $E$, the state condition
\[
                     \Phi(s):\quad x_0=0,\quad y_3>0,\quad v_2\ge2
\]
implies that the set is pending, because 0, and hence 47, is absent.
Second, a pending set can cease to be pending only by revealing 47.
At that step $L>\ell$. Indeed, 47 is last in residue 2, with at least
two revealed predecessors, including at least one target. Thus the
actual loss is at least one and strictly exceeds $(x_2-1)_+$.

The certificate gives a nonnegative integer $R(s)$ at each state,
with $R(\text{empty})=255$ and $R(\text{full})=836$. For every allowed
transition from $s'$ to $s$ the checker verifies
\begin{equation}\label{eq:bellman}
 R(s')-[\Phi(s)]\bigl(R(s')\bmod 2\bigr)+2 f(v,r)
                    \ \le\ R(s)+2\ell .
\end{equation}
No state or edge meeting the digit conditions is pruned. To generate
the certificate, take states in mixed-radix order, starting with the
empty state. Each predecessor has a smaller index. Maximize
$R(s')+2f(v,r)-2\ell$ over all predecessors, then clear the low bit
if $\Phi(s)$ holds. This computes the least label satisfying
\eqref{eq:bellman} for those predecessors, since the increments are
even.

\begin{proposition}\label{prop:credit}
These inequalities imply both required upper bounds.
\end{proposition}
\begin{proof}
Let $U$ be the sum of full later charges and $V$ the sum of actual
gap-9 losses so far. There are $\sum_{j=0}^{47}\floor{j/9}=105$
gap-9 comparisons before losses. We maintain
\[
                  2(127+U)\le R(s)+2V,\qquad 127=22+105,
\]
strictly under $E$ when the set is not pending. Initially $254<255$.
The weak inequality follows from~\eqref{eq:bellman} and $L\ge\ell$,
since dropping the low bit on the right of the previous inequality
is harmless for an even left side. Under $E$ with a nonpending
destination, $\Phi(s)$ is false, so no bit is dropped. Either the previous
inequality was strict or a pending set just ceased to be pending and
$L>\ell$. This proves the induction. The full set is not pending,
so $R=836$ gives at most 418 comparisons, strictly fewer under $E$.
Adding the optional comparison proves the claim.
\end{proof}

\head{Kernel computation.}
For both certificates a natural number stores a column of bits, one
per simultaneous instance. Proofs by projection to any bit connect the
parallel operations to scalar insertion, arithmetic and rank thresholds.
The upper check uses 486 pages of 810,000 states and ten bit columns
per page for $R$. The first six digits select a lane within a page.
Decreasing $y_i$ by one decreases its digit by one. Decreasing $x_i$
by one decreases its digit by $x_i$. Thus predecessor lookups for the
first six digits are shifts within a page, masked by the allowed moves.
For the last three digits we read the same lane of an earlier page.
The kernel reduces the Boolean checks on the supplied data.
The final theorem depends only on
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The general pruning algorithm of Section~\ref{sec:bound} and the
remaining 26 rows use external computations.

\section{Reproducing the calculations}\label{sec:replay}

The driver \code{verification/replay.py} matches \code{data/optima.tsv}
with the \code{.exceptions} files and simulates all 53 attaining inputs.
The \code{.upper} files list cost, gaps in increasing order and ranks
in array order. The script \code{verification/tables.py} checks both
printed tables and the three extra inputs at size 71.

\head{Lower stream.}
The detached file named by $n$ with extension \code{.bin} lists the
roots in increasing mask order, with bit $j-2$ indicating gap $j$.
Within each tree use preorder in the recursion of
Section~\ref{sec:lower}, omitting excluded branches. At a visited node
read one unsigned byte $k$ followed by $k$ permutations of $n$ unsigned
bytes each, in array order. There are no other fields. The checker
\code{check.cpp} verifies permutations, counts tables with a carry
above 64 bits, and requires exact end of file. It computes all scores directly.
The driver requires the entire exception list, the
size, the SHA-256 digest and the counts in \code{data/certificates.tsv}
to agree. There are 242,441,632 example occurrences. Together the
streams cover
\[
 \sum_{n=48}^{74}2^{n-2}=2^{73}-2^{46}
       =9\,444\,732\,895\,370\,546\,249\,728
\]
tables, excluding all but 53 at their respective strict thresholds.

\head{Upper calculation.}
Each file in \code{data/prices} is named by $n$, a hyphen and $g$.
Its header gives
$n,g,h$, the guard or zero, and $\lambda$. It then lists $P_r(X,Y)$
in increasing order of $r$, mask $X$, mask $Y$, with $Y$ varying
fastest. Bit $j$ represents chain index $j$. The CPU implementation
in \code{bounded.cpp} and \code{prices.hpp} computes the bounds and
the reverse maximum with integers. It checks that $0\le c<32$ and
the packed fields fit. Potential entries have magnitude at most
200,000 and $\lambda\le4096$. Each adjusted weight has magnitude
below $800\,000+4096(31+8)<10^6$. With at most 74 edges the sums
fit in signed 32-bit arithmetic.

Both reverse implementations compare whole masks on hash collisions.
The CUDA version recovers the new mask from a parent index and a
removed position. An atomic operation claims a slot until the end of
the layer. Other masks probe onward, so copies of one mask meet at one
slot, updated by atomic maximum with the score in the high bits.
Capacity failure gives no bound. CPU and CUDA agree on maxima, total
state counts and peak layer sizes for $B,C,D$. Both use the CPU for $A$.

\subsection{Size and cost}

Let $Z=\prod_r(m_r+1)$ and $b=\max_r m_r$. In the size range here,
a mask takes a bounded number of machine words. Directly evaluating
each possible tip through the three remaining passes gives a bound
of $O(n^2 Z)$ word operations for \eqref{eq:forward} and its adjusted
version, with $O(hZ)$ words before compression. For the local minima,
enumerating each middle shape and removed bit with one neighboring
shape at a time takes $O(hb\,4^b)$ operations. Combining the two tables
by neighbor sizes adds $O(hb^3 2^b)$ operations.

Split the residues into two parts and discard masks violating internal
$g$ implications. For masks $x\subseteq I$, $y\subseteq J$ on the
resulting position sets, the remaining $g$ conditions are
\[
        I\cap(y-g)\subseteq x,\qquad
        x\cap\bigl((J\setminus y)+g\bigr)=\varnothing,
\]
the implications crossing the split in either direction. Translations
drop positions outside the array. Check the guard separately.

Let $N$ count expanded reverse masks, including the full mask and
excluding the empty mask, and $M_*$ be the largest layer. At most
$nN$ removals are tried. Even linear search for duplicates gives
$O(nN(n+M_*))$ word operations with $O(M_*)$ additional words.
This can be exponential. Across the 53 calculations,
$N$ sums to 3,769,887,256. The largest layer contains 118,737,234
masks for $56B$ at size 69.

\clearpage
\subsection{Resources}

\begin{table}[!ht]
\centering
\caption{Local checks on a shared machine. Each time is the sum of
elapsed times for 27 separate size checks. Memory is the largest
single host process resident set reported by GNU time.}\label{tab:costs}
\smallskip
\begin{tabular}{@{}lrr@{}}
\toprule
Calculation & Seconds & Peak KiB\\
\midrule
Lower streams with hashes & 542.79 & 26,360\\
Upper bounds, CPU & 4,957.77 & 9,379,248\\
Upper bounds, CUDA except for $A$ & 36.67 & 208,732\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:costs} gives resource measurements on an Intel Core
i9-12900K with 62 GiB of visible RAM and an NVIDIA GeForce RTX 3090
with 24 GiB of device memory. The CPU and
CUDA upper runs used six and two OpenMP threads respectively.
The largest sampled device allocation was 10,570 MiB, which need
not be the instantaneous peak. A combined CUDA replay including
hashes and attaining inputs took 496.21 seconds. The raw files use
16,513,898,138 bytes and their separate Zstandard archives
9,221,548,325 bytes. Storing both needs 25.74 GB of payload.
The reverse runs keep no disk traces.

A second lower checker uses sets of earlier ranks to price insertions
and checks the interval partition. Enumerating 21,628,160 local
triples with a specified removal reproduces all 54,961 finite minima
in~\eqref{eq:local}. CPU and GPU forward values agree cell by cell
for $B,C,D$. An unpruned forward calculation verifies all four
maxima for $A$.

A clean Lean 4.37.0 build with three threads took 790 seconds.
The largest sampled sum of resident sets was 10.01~GiB. Sampled
project space stayed below 0.8~GB. The Lean project and the general upper
checks need no detached data. The full exclusion proof through 74
requires the detached streams. Outside size 48 the results depend
on the external programs and their execution.

\end{document}